%% file: main.tex
\documentclass[11pt]{article}
\usepackage{amsmath,amssymb}
\usepackage[margin=26mm]{geometry}
\usepackage{longtable,booktabs,array,calc}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Universality and sharp imbalance thresholds in fixed-alphabet line-sum systems},pdfauthor={Tae Coshida}}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\makeatletter
\def\ps@plain{\let\@mkboth\@gobbletwo
  \let\@oddhead\@empty\let\@evenhead\@empty
  \def\@oddfoot{\hfil\normalfont\small Version 4, Preprint\quad\textbar\quad\thepage\hfil}
  \let\@evenfoot\@oddfoot}
\makeatother
\title{Universality and sharp imbalance thresholds\\in fixed-alphabet line-sum systems}
\author{Tae Coshida}
\date{Version 4, Preprint, 28 December 2026 \\
\small Prior published version: \href{https://doi.org/10.5281/zenodo.25466797}{10.5281/zenodo.25466797} \\
\small Not peer reviewed.}
\begin{document}
\maketitle
\begin{abstract}
We study the axis-line-sum matrices on grids of a fixed alphabet size
\(q\) as dimension \(D\) varies. Two different sharp thresholds emerge.
For primitive integer circuits, let \(H\) and \(m\) be the largest
and smallest nonzero magnitudes. The critical ratio \(H/m\) is three
for \(q=3\), and \((r+1)/r\) for \(q\ge4\), where
\(r=\lfloor(q-1)/2\rfloor\). Below the threshold the primitive height
is bounded by two or one, respectively; at equality the extremal height
is \(2^{2^{\Theta(D)}}\) for each fixed alphabet. We determine the
least dimension with a critical primitive circuit: four for \(q=3\),
and three for every \(q\ge4\). In three dimensions, every reduced
rational ratio \(p/s\ge1\) is attained with alphabet size \(p+s\)
(the ratio-one binary case is immediate). For \(q\ge5\) the least
critical support size in dimension three is \(\Theta(q)\).
These finite-dimensional statements are separate from the quantitative
height-growth bounds. Separately, the
masked line-sum systems realize every finite homogeneous integer
linear system if and only if \(q\ge3\): one mask and a fixed set of
readout cells give a bijection of solutions over every abelian group,
including a generator-preserving isomorphism of integral
presentations. A deterministic signed-row construction gives an explicit
logarithmic bound on the dimension in terms of the matrix encoding.
Consequently every finitely generated abelian group occurs as a
masked transpose cokernel for \(q\ge3\), whereas for \(q=2\) only the
trivial group and the infinite cyclic group occur. We distinguish
universality, which allows signed sums, from the magnitude control
needed for the circuit theorem. Companion Lean declarations certify
the core results and explicit bounds, with the scope of formalization
and derived asymptotics specified in the paper.
\end{abstract}

\section{1. Imbalance and primitive height}
Write \([q]=\{0,\ldots,q-1\}\). The matrix \(A_{q,D}\) has one column
for each point of \([q]^D\) and one row for each axis line, with a one
at every incident point and zeros elsewhere. Each line varies a single
coordinate over all \(q\) symbols. We take \(D\ge1\). An array belongs to the kernel precisely when all of its line sums are zero.
A
\textbf{primitive circuit} is a nonzero integer array in this kernel
whose entries have greatest common divisor one and whose support is
inclusion-minimal among nonzero rational kernel elements. The support
condition is equivalent to the rational kernel on that support being a
line. Indeed, two independent solutions there would allow cancellation
at some nonzero coordinate. Ranks over \(\mathbb Q\) and \(\mathbb R\)
agree for these matrices.

Define \[
m(g)=\min_{g(x)\ne0}|g(x)|,\qquad H(g)=\max_x|g(x)|,\qquad
\kappa(g)=H(g)/m(g).
\]

For each fixed \(q\ge3\), define
\[
 \rho_q=\begin{cases}
 3 & q=3,\\
 (r+1)/r,\quad r=\lfloor(q-1)/2\rfloor & q\ge4 .
 \end{cases}
\]
Let \(F_q(D)\) be the largest \(H(g)\) among primitive circuits of
\(A_{q,D}\) with \(\kappa(g)=\rho_q\), with default value zero for
an empty class. Define \(M_q(D,K)\) analogously with \(\kappa(g)\le K\).
Each support contributes at most two primitive circuits. Indeed, a
rational multiple of a primitive integer vector can be integral only
if the denominator in lowest terms divides every entry.

\textbf{Theorem 1.} For every fixed \(q\ge3\) the following hold.
\begin{enumerate}
\item If \(1\le K<\rho_q\), then \(M_3(D,K)\le2\) for \(q=3\),
and \(M_q(D,K)=1\) for \(q\ge4\).
\item The equality class is nonempty for all sufficiently large \(D\), and
\[
 \log_2\log_2 F_q(D)=\Theta(D).
\]
For every real \(K\ge\rho_q\), the same estimate holds for \(M_q(D,K)\).
\end{enumerate}
For example, the thresholds for \(q=3,4,5,6,7\) are respectively
\(3,2,3/2,3/2,4/3\). For every \(q\ge5\) the threshold is strictly below two.
All asymptotic constants may depend on \(q\).
The explicit sufficient dimensions in Sections 2--9 control the
quantitative height-growth constructions, without claiming their
optimality. Section~\hyperref[sec:hia]{1A} determines the least dimension
for nonemptiness alone.

\textbf{Strict inequality for \(q\ge4\).}
On a line where the counts of positive and negative entries differ, the
smaller count \(s\) is positive and \(2s+1\le q\). Equality of total
positive and negative magnitudes gives \(sH\ge(s+1)m\).
Thus \(H/m\ge1+1/s\ge\rho_q\). Below this ratio, the sign array itself
has zero line sums. It is supported on the circuit, so all nonzero
magnitudes are equal and primitivity makes them one.
The product of \(D\) copies of \((1,-1,0,\ldots,0)\) attains one.
On its support each line through a nonzero point has just two allowed
positions, forcing alternating signs and determining the array from
one value. \(\square\)

\textbf{Strict inequality for \(q=3\).}
Write \(m=m(g)\) and set
\(h(x)=\operatorname{sgn}(g(x))\lfloor|g(x)|/m\rfloor\). A line with two
nonzero entries has opposite entries, so rounding preserves its sum. On
a line with three nonzero entries, after changing the overall sign and
reordering, the equation has the form \(a+b=c\) with positive integers.
Since \(m\le a,b\) and \(c<3m\), both summands are below \(2m\) and
\(2m\le c<3m\). Rounding gives \(1+1=2\). Thus \(h\) is a nonzero
integer kernel element on the same support. It is a rational multiple of
\(g\), and that multiple is integral by primitivity. At any coordinate
of magnitude \(m\) the multiple is \(1/m\). Hence \(m=1\), proving the
claim. The same proof applies to matrices with at most three nonzeros
per row, all in \(\{-1,1\}\), by absorbing the row signs. At equality the line type \((3,3,-6)\) with global minimum \(m=2\) rounds to \((1,1,-3)\). Proposition 7 at \(n=0\) provides a circuit where this line type occurs up to sign and permutation: otherwise rounding would preserve every line, forcing \(m=1\) by the preceding argument. \(\square\)

For the ternary construction in Sections 2--7 write \(C=\mathbb Z/3\mathbb Z\),
\(A_D=A_{3,D}\), and \(F(D)=F_3(D)\). We use the constants
\[
 A=24\cdot3^{10},\qquad B=32\cdot3^{10},\qquad D_0=2A+B=4\,723\,920.
\]
Section 8 treats \(q\ge4\). Section 9 gives the common upper bound.
Sections 10--12 give the independent universality threshold.
This second part concerns the whole supported kernel, rather than
one primitive generator. Universality alone does not preserve
the magnitudes of individual coordinates:
a zero-line-sum lift may contain signed sums of the selected values.
The two parts therefore exhibit complementary properties of the same
fixed-alphabet geometry, rather than deriving one threshold from the other.
\subsection{Related work}\label{related-work}

The pairwise ratios of a fixed circuit occur in {[}DHNV, Definitions
2.6--2.7 and (5){]}. Maximizing them over the pairs in its support gives
our \(\kappa(g)\). Ekbatani, Natura and Végh {[}ENV, Definition 1.1{]}
distinguish the maximum of this ratio over all circuits from the maximum
primitive height. A fixed ratio alone imposes little restriction on an
arbitrary rational line. For example, \((t,t+1,3t)\) is primitive and
has ratio three for every positive integer \(t\). The specific family of
full line-sum matrices matters here. The elementary rounding argument
above is related to the gap in the circular flow spectrum of signed
cubic graphs studied by Schubert and Steffen {[}SS{]}: the circular flow
number of a signed cubic graph is either three or at least four. With
minimum magnitude normalized to one, the circular parameter equals one
plus the ratio used here. Our setting instead allows zero entries and
arbitrary numbers of occurrences of each variable; support minimality
and primitivity force the original magnitudes to be small.

For the same ternary matrices, Houlberg {[}H, Theorem 3{]} reports
\(\log_2\max_g\kappa(g)=\Theta(D2^D)\). Since \(m(g)\ge1\), this already
gives doubly exponential unrestricted heights. In the construction of
{[}H, Section 2.2, Definition 5{]}, the input and output retain their
absolute ratio under primitive normalization. A gain greater than three
therefore gives a circuit outside the class defining \(F(D)\). The
question here is how large the \emph{smallest} nonzero entry can become
while the largest stays exactly three times as large.

The reconstruction of a zero-line-sum array from its binary face appears
in {[}P, (1), Proposition 9{]}. The determinant argument and the use of
an additional axis have close precedents in {[}H, Lemmas 4 and 6{]}.
Potapov and Taranenko {[}PT, Section 3, Theorems 5--6{]}, using a
trifferent-code existence theorem attributed there to Körner and Marton {[}KM{]},
use ternary codes separating every triple to count vertices of the
polytope of nonnegative arrays with line sums one. Our colorings must
keep certain triples unseparated in \textbf{every} coordinate, separate
all other triples somewhere, and isolate specified subsets. The
construction below addresses these simultaneous requirements. The transportation universality results of De Loera and Onn {[}DO1, DO2{]} allow varying side lengths in three-way tables; their statements do not provide the simultaneous fixed-alphabet, controlled-ratio and logarithmic-dimension guarantee used below. The polystochastic vertices considered by Taranenko {[}T{]} have no nonzero supported zero-line-sum perturbation, whereas the support of a circuit carries a one-dimensional kernel. The comparison is
with the cited results and carries no claim of exhaustive priority.

\paragraph{Universality and addressing.}
The coordinate bijections in {[}DO1{]} apply to rational transportation
polytopes and their integer points. Petrovi\'c, Thoma and Vladoiu
also obtain correspondences on integer kernels, Graver bases and
circuits in almost three-uniform hypergraphs {[}PTV, Theorem 3.2{]},
for matrices without zero rows or columns. These are not the same
constraint geometry as a fixed-alphabet Cartesian power with all
axis lines. Here we allow forbidden cells and homogeneous equations
over arbitrary abelian groups. The integral presentation, with its
specified generator classes, is part of the comparison; an isomorphism
of free integer kernels alone need not detect torsion.

The qualitative logarithmic dimension bound for bounded-width
relations can also be obtained from classical superimposed codes
{[}KS{]} and the binary face formula. After introducing fresh signed
copies and negations, the relations may be taken to be zero sums of
at most three distinct variables. Assign the variables distinct binary
addresses such that no address support is contained in a union of up to
three other supports. The face fixing to zero all positions outside a
row's union selects exactly the variables of that row among the
assigned addresses. Pinning all unassigned anchors to zero gives
the corresponding equations by the face formula. Independent
fair bits give such an address family of length logarithmic in
the variable count by a union bound. This is a synthesis of established
ideas, not a priority claim for qualitative logarithmic realization.
The explicit construction in Sections 10--12 uses deterministic paired
codes with separate dimension costs for variables, rows and slots,
and handles arbitrary signed row width and repeated occurrences.

\input{hia-main.tex}

\section{2. A system of zero sums}\label{a-system-of-zero-sums}

Fix an integer \(n\ge0\). Use distinct labels in the sets \[
E_0=\{a,b,c\},\qquad E_i=\{r_i,s_i\}\ (1\le i\le n),\qquad
P=\{u,v\},\qquad V=\{\ast,0,\ldots,n\}.
\] Call the members of the \(E_i\) and \(P\) \textbf{ordinary
positives}, and call the members of \(V\) \textbf{vertices}. For each
ordered pair of distinct vertices \(i,j\) add an \textbf{arm} \(b_{ij}\)
with tail \(i\) and head \(j\). The full label set \(L\) has \[
M=|L|=(2n+5)+(n+2)+(n+2)(n+1)=(n+3)^2
\] members. The following subsets of \(L\) will be called rows. These
are auxiliary equations on label weights, distinct from the lines of the
ambient array.

\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
Row & Indices \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\{\ast\}\cup E_0\), \(\{\ast\}\cup P\) & Both rows \\
\(\{0,e,p\}\) & \(e\in E_0,\ p\in P\) \\
\(\{i,u,e\}\) & \(1\le i\le n,\ e\in E_i\) \\
\(\{i-1\}\cup E_i\) & \(1\le i\le n\) \\
\(\{i,u,b_{ij}\}\) & \(i,j\in V,\ i\ne j\) \\
\end{longtable}

There are \(M+1\) rows. Call those without arms the \textbf{core rows}.
For distinct vertices put \[
Q_{ij}=\{i,j,b_{ij},b_{ji}\}.
\] We call \(Q_{ij}\) a square. Its role is to control sums involving
two vertices.

Set \(t=2^n\), \(m=2t\) and define the integer weights \[
\begin{aligned}
w(e)&=3t-2^{n-i} &&(e\in E_i,\ 0\le i\le n),\\
w(u)&=w(v)=3t,\qquad w(\ast)=-6t,\\
w(i)&=-6t+2^{n-i} &&(0\le i\le n),\\
w(b_{ij})&=-w(i)-3t &&(i,j\in V,\ i\ne j).
\end{aligned}
\] Each row has sum zero by substitution, and each square has sum
\(-6t=-3m\). Two vertices by themselves would contribute more than
\(3m\) in magnitude. The two arms restore the desired bound whenever
both vertices occur.

\textbf{Lemma 2.} Over \(\mathbb Q\) or \(\mathbb Z\), any assignment
\(z\) summing to zero on all rows equals \(\delta w\), where
\(\delta=z(u)-z(e_n)\) for any \(e_n\in E_n\).

\textbf{Proof.} Subtracting the rows through vertex \(0\) makes \(z\)
constant on \(E_0\) and on \(P\). Similarly each \(E_i\) has a common
value \(x_i\). Write \(p=z(u)\). The rows at \(\ast\) yield \(3x_0=2p\),
and the rows at vertex \(i-1\) give \(2x_i=p+x_{i-1}\) for
\(1\le i\le n\). Thus \(p-x_i=2^{n-i}\delta\), including the case
\(n=0\). Substituting \(x_0=p-2^n\delta\) gives \(p=3t\delta\). The rows
then determine each vertex and arm as asserted. In particular
\(w(u)-w(e_n)=1\). \(\square\)

\section{3. Which triples can be
separated?}\label{which-triples-can-be-separated}

A coloring \(c:L\to C\) is \textbf{admissible} if every core row uses at
most two colors and if each unordered pair of vertices obeys the
following rule. Normally \(b_{ij},b_{ji}\) copy \(i,j\) respectively.
They may exchange these colors if \(c(u)\in\{c(i),c(j)\}\). This rule
ensures that all arm rows and squares also use at most two colors. Call
a triple of distinct labels \textbf{prescribed} if contained in a row or
a square. Call a triple \textbf{rainbow} if its three colors are
distinct.

We need a family of admissible colorings fulfilling three types of
demands, with a possibly different coloring for each demand.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Separate each distinct pair of labels.
\item
  For every row \(R\) and \(x\notin R\), give \(x\) a color absent from
  \(R\).
\item
  Make each unprescribed triple rainbow.
\end{enumerate}

\textbf{Lemma 3.} Each demand has an admissible witness.

\textbf{Proof for pairs and rows.} Binary colorings of the ordinary
positives and vertices always obey the core constraints. With direct arm
colors, two labels can be distinguished by giving their representatives
different colors, where an arm is represented by its tail and all other
labels represent themselves. The only collision is among a vertex and
its outgoing arms. Give the common tail color \(0\), give the head of
one arm in the pair color \(1\), and exchange the colors for that arm
and its reverse. All other ordinary positives and vertices have color
\(0\). The other label still has color \(0\).

For a row \(R\), let \(i\) be its unique vertex. Its only possible arm
has tail \(i\). If the representative of \(x\) lies outside \(R\), color
only that representative \(1\) and use direct arms. Otherwise
\(x=b_{ij}\) for some \(j\ne i\). Color only \(j\) by \(1\) among the
vertices and ordinary positives and exchange just that pair of arms. The
arm in \(R\), if present, differs from \(x\) and still has color \(0\).

\textbf{Proof for triples.} All unspecified ordinary positives and
vertices below have color \(0\), and all arms copy their tails except
for stated exchanges. A vertex is counted as its own tail. We split by
the number of ordinary positives in the triple.

\textbf{Three ordinary positives.} If two occur together in no core row,
give those two colors \(1,2\). Every core row sees at most one of them.
Otherwise inspection of the row list places the triple in \(E_0\cup P\)
or makes it \(E_i\cup\{u\}\) for some \(i\ge1\). The triple \(E_0\) is
prescribed. In a mixed triple in \(E_0\cup P\), give the two members of
the same group colors \(1,2\), the remainder of that group color \(1\),
and vertex \(\ast\) color \(1\). The other group is all \(0\), so the
rows through \(0\) are safe. For \(E_i\cup\{u\}\) give the two members
of \(E_i\) colors \(1,2\) and vertex \(i-1\) color \(1\). Only the row
\(\{i-1\}\cup E_i\) sees both positive colors.

\textbf{Two ordinary positives.} If they share no core row, give them
colors \(1,2\) as before. Otherwise the core rows containing this pair
have a unique vertex \(h\). The following table assigns \(h\) color
\(1\), keeps the other vertices at \(0\), and specifies all nonzero
ordinary positives. In every case the pair uses \(1,2\) and
\(c(u)\in\{0,1\}\).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Pair
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Vertex \(h\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Assignment
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Two members of \(E_0\) & \(\ast\) & Give them \(1,2\) and the third
member \(1\). \\
\(u,v\) & \(\ast\) & Give \(u,v\) colors \(1,2\). \\
\(e\in E_0,\ p\in P\) & \(0\) & Give both members of \(P\) color \(1\)
and \(e\) color \(2\). \\
\(u,e\) with \(e\in E_i,\ i\ge1\) & \(i\) & Give \(u,e\) colors
\(1,2\). \\
Both members of \(E_i,\ i\ge1\) & \(i-1\) & Give them \(1,2\). \\
\end{longtable}

To check the table, any core row seeing both \(1\) and \(2\) among its
positives has vertex \(h\) and no positive of color \(0\). Any row at
\(h\) seeing \(2\) among its positives also has no positive of color
\(0\). All other rows use at most two colors. A third label with tail
different from \(h\) has color \(0\) with the direct assignment. Vertex
\(h\) itself would make the triple prescribed. For an arm with tail
\(h\), exchange its pair to give it color \(0\), which is permitted
since the endpoint colors are \(1,0\).

\textbf{One ordinary positive \(p\).} For distinct tails give the two
tails colors \(1,2\), with all ordinary positives at \(0\). Suppose both
tails are \(i\). If \(p=u\), a vertex and an outgoing arm would give a
prescribed row. For two outgoing arms give their distinct heads colors
\(1,2\) and exchange both pairs, leaving \(i\) and \(u\) at \(0\).

For \(p\ne u\) choose one of the two labels that is an arm \(b_{ij}\).
We give \(p\) color \(1\), \(u\) color \(0\), and the two endpoints
colors \(0,2\) in a suitable order. If \(p\in E_k\), color all of
\(E_k\) by \(1\). Only vertex \(k\) must avoid color \(2\), so put \(2\)
on an endpoint different from \(k\). If \(p=v\), only \(\ast\) and \(0\)
must avoid \(2\) when the other ordinary positives are \(0\). If the
endpoints are precisely \(\ast,0\), give \(\ast\) color \(0\), vertex
\(0\) color \(2\), and all of \(E_0\) color \(2\). The rows at \(\ast\)
then use \(\{0,2\}\) or \(\{0,1\}\), and each row at vertex \(0\) uses
at most two colors. In all cases exchange the chosen pair. The other
label with tail \(i\) retains the tail color.

\textbf{No ordinary positives.} Give all ordinary positives a single
common color, which leaves all vertices unrestricted. Three distinct
tails can receive three different colors directly. With a single tail
\(i\), give \(i\) and the positives color \(0\), give the heads of two
selected arms colors \(1,2\), and exchange both pairs. The third label
stays at \(0\).

For tails \(i,i,j\) with \(i\ne j\), suppose one of the two labels at
\(i\) is an arm to \(k\ne j\). Assign \(i,j,k\) colors \(0,1,2\)
respectively, put the positives at \(0\), and exchange just the pair
between \(i\) and \(k\). Otherwise the labels at \(i\) are \(i,b_{ij}\).
The third label lies in their square unless it is \(b_{jk}\) for
\(k\notin\{i,j\}\). In this last case give \(i,j,k\) colors \(0,1,2\),
put all positives at \(1\), and exchange both pairs \(ij,jk\). The three
labels now have colors \(0,1,2\). This exhausts the cases. \(\square\)

\section{4. A short family of
colorings}\label{a-short-family-of-colorings}

\textbf{Lemma 4.} All demands can be met by a list of \[
s=3^{10}(6j+2),\qquad j=\lfloor\log_2(n+3)\rfloor+1
\] admissible colorings.

\textbf{Proof.} Choose a tape \(T\in C^L\) uniformly, giving the labels
independent proposed colors. We first define a retraction \(\rho\) from
tapes to admissible colorings. The colors on \(V\cup\{u\}\) stay fixed.
Use the following blocks, each with fixed labels and free labels.

\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
Block & Fixed labels & Free labels \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Base & \(\ast,0,u\) & \(E_0\cup\{v\}\) \\
Level \(i\), \(1\le i\le n\) & \(i-1,i,u\) & \(E_i\) \\
Pair \(\{i,j\}\subseteq V\), \(i\ne j\) & \(i,j,u\) & \(b_{ij},b_{ji}\) \\
\end{longtable}

In each block keep all proposals if their restriction to the block
extends to \emph{some} admissible coloring of \(L\). Otherwise reset the
free labels of the base or a level to \(T(u)\), and reset an arm pair to
the direct endpoint colors. The free parts form a partition of the
labels outside \(V\cup\{u\}\). The extension tests refer only to the
input restrictions, so no order of processing is needed.

Every row lies in a single block with all its free labels controlled by
that block. Every arm rule is also internal to one block. If proposals
are retained then the witnessing extension certifies each corresponding
constraint. After a reset, a row sees only the colors of \(u\) and its
vertex, and reset arms are direct. Thus \(\rho(T)\) is admissible. An
admissible tape passes every test, proving the retraction property. This
is a finite existence argument with no running-time estimate for the
extension tests.

\textbf{Forcing a demand with eleven symbols.} A partial assignment on a
set of tape positions forces a demand if every completion succeeds after
applying \(\rho\). For \(x\) fixed by the retraction put \(S_x=\{x\}\),
and for a free label let \(S_x\) be its whole block. Agreement on
\(S_x\) with an admissible coloring \(c\) gives \(\rho(T)(x)=c(x)\),
since \(c\) witnesses extendibility. Define \(\eta(x)\) to be \(x\) for
a fixed label, \(u\) for a free ordinary positive, and the tail for an
arm. Then \(\eta(x)\) is fixed and belongs to \(S_x\). Whether proposals
are kept or reset, \[
T(x)=T(\eta(x))\quad\Longrightarrow\quad \rho(T)(x)=T(\eta(x)).
\]

Any two dependency sets \(S_x,S_y\) have union of size at most eleven.
Indeed, the only possible seven-element set is the base block, every
other nonsingleton has size five, and all nonsingletons contain \(u\).
Without the base block the union has size at most nine. The dependencies
of the labels in any one row or square lie in a single block.
Consequently, for a pair or a row and an outsider, agreement with a
witness from Lemma 3 on at most eleven positions suffices. The same
reasoning covers a triple whose three dependency sets have union of size
at most eleven.

Suppose now that a triple \(x,y,z\) of distinct labels has \[
|S_x\cup S_y\cup S_z|>11.
\] Choose the order so that \(x\) is free, taking a label with the base
block as its dependency set if possible. Such a free label exists, and
neither \(S_y\) nor \(S_z\) can then be the base block. Otherwise two
labels would have the same block, contrary to the displayed inequality.
In particular \(|S_y\cup S_z|\le9\). Also \(x\notin S_y\cup S_z\),
because a free label belongs only to its own block.

Set \(h=\eta(x)\). The three labels \(h,y,z\) are distinct. If \(h=y\),
then \(S_y=\{h\}\subseteq S_x\) and the original union lies in two
dependency sets, a contradiction. The same holds if \(h=z\). If
\(h,y,z\) were prescribed, \(S_y\cup S_z\) would be contained in a
single block, again giving a union of size at most eleven with \(S_x\).
Thus Lemma 3 supplies an admissible \(c\) with \(c(h),c(y),c(z)\)
distinct. Require agreement with \(c\) on \(S_y\cup S_z\cup\{h\}\) and
set \(T(x)=c(h)\). These conditions are consistent and use at most
\(9+2=11\) positions. The implication above gives \(\rho(T)(x)=c(h)\),
while \(\rho(T)(y)=c(y)\) and \(\rho(T)(z)=c(z)\). This proves the
forcing assertion.

\textbf{Color symmetry.} For any permutation \(\pi\) of the three
colors, \[
\rho(\pi\circ T)=\pi\circ\rho(T).
\] Indeed, admissibility is invariant under renaming colors. Applying
\(\pi\) or \(\pi^{-1}\) to an extension proves that the same blocks pass
the test, and copying a color commutes with \(\pi\). Satisfaction of a
demand is also invariant. For any nonvacuous demand a forcing assignment
must use at least two colors. Otherwise it could be completed to a
constant tape, which is admissible and fails the demand. The six
permutations therefore give six different assignments on the same set of
\(r\le11\) positions, since a permutation fixing two colors fixes all
three. The corresponding sets of completions are disjoint. Each has
\(3^{M-r}\) members, so the success probability is at least \[
6\cdot 3^{-r}\ge 6\cdot3^{-11}=2\cdot3^{-10}.
\] Vacuous demands succeed with probability one. The exponent ten in the
probability bound follows from counting disjoint events. The forcing
argument above uses up to eleven positions.

\textbf{Simultaneous coverage.} Count ordered indices, including vacuous
demands for repeated labels, prescribed triples and insiders. The count
is \[
N=M^2+(M+1)M+M^3=M(M+1)^2\le 2(n+3)^6\le 2^{6j+1}.
\] Use the weaker floor \(p=3^{-10}\) to keep the sample length simple.
For \(s\) independent tapes, the probability that at least one demand is
missed is at most \[
N(1-3^{-10})^s\le \exp(\ln N-s/3^{10})\le e^{-1}<1.
\] Here \(\ln N\le(6j+1)\ln 2\le6j+1\). A successful list therefore
exists. \(\square\)

Fix such a list \(c_1,\ldots,c_s\). Its words \(a(x)=(c_b(x))_{b=1}^s\)
are distinct by pair separation. For masks \(S_b\subset C\) of size at
most two, define the active labels \[
U(S)=\{x\in L:\ c_b(x)\in S_b\text{ for every }b\}.
\] Every row \(R\) occurs as \textbf{exactly} such a set. Take
\(S_b=c_b(R)\). The size bound holds by admissibility, and for each
outsider some coloring excludes its color from the image. This
simultaneous choice is consistent even when one coloring excludes
several outsiders.

\section{5. Controlling all overlaps}\label{controlling-all-overlaps}

\textbf{Lemma 5.} For every collection of masks as above, \[
\sum_{x\in U(S)}w(x)=0
\quad\text{or}\quad
m\le\left|\sum_{x\in U(S)}w(x)\right|\le3m.
\]

\textbf{Proof.} Write \(U=U(S)\). Every triple in \(U\) is prescribed,
since a rainbow coordinate would require three allowed colors. In each
coloring the multiset of colors on two vertices equals that on the
corresponding two arms. Therefore \[
i,j\in U \quad\Longleftrightarrow\quad b_{ij},b_{ji}\in U
\qquad(i\ne j).
\] If two vertices are present their whole square is present, and any
third label together with those vertices must belong to that square.
Thus \(U\) is precisely the square and its sum is \(-3m\).

Assume there is at most one vertex. For \(|U|\ge3\), a triple containing
an arm cannot lie in a square, because it would contain both arms and
force both vertices. Hence it must be the unique arm row of that arm. No
fourth label can extend this triple, as replacing one of the other two
labels would produce a different triple containing the same arm. The sum
in this case is zero.

With no arms and at most one vertex, the only prescribed triple of
ordinary positives is \(E_0\). If all three occur, there is no fourth
ordinary positive, and any vertex present must be \(\ast\) because a
pair from \(E_0\) occurs only at \(\ast\). The sum is then \(3m\) or
zero. With precisely two ordinary positives and a vertex, a prescribed
triple is a full three-element row or consists of \(\ast\) and two
elements of \(E_0\). Its sum is respectively zero or \(-m\).

Finally the empty sum is zero. Ordinary positives and arms have weights
in \([m,3m/2]\), and vertex magnitudes lie in \([5m/2,3m]\). A positive
pair sums to a value in \([2m,3m]\), and a mixed pair has magnitude in
\([m,2m]\). This covers every remaining set. \(\square\)

\section{6. Four-axis boxes and support
minimality}\label{four-axis-boxes-and-support-minimality}

For \(a\in C\) let \(v_a\) take values \(0,1,-1\) at \(a,a+1,a+2\)
respectively, with subscripts and arguments read modulo three. Define \[
P_a(y)=\prod_{r=1}^4 v_a(y_r),\qquad
q_a=(a+1,a+1,a+2,a+2)\in C^4.
\] Each \(P_a\) has zero line sums, vanishes on words containing all
three symbols, and satisfies \(P_a(q_b)=\mathbf 1_{a=b}\).

\textbf{Lemma 6.} If \(h:C^4\to\mathbb Q\) has zero line sums and
vanishes on words containing all three symbols, then \[
h=\sum_{a\in C}h(q_a)P_a.
\] The formula also holds over \(\mathbb Z\).

\textbf{Proof.} Fix \(a\) and restrict to nonconstant words in
\(\{a+1,a+2\}^4\). Adjacent such words differ in one place, and their
three common coordinates must use both symbols. The third completion
contains all three symbols. Thus \(h\) changes sign across each edge, as
does \(P_a\). The graph is connected. Indeed, the positions of \(a+2\)
form a nonempty proper subset of four positions. Every such subset can
be reduced to a singleton by deletions, and any two distinct singletons
are connected through their union. Since \(P_a(q_a)=1\), the formula
holds here, and the other two powers vanish. Varying \(a\) covers all
two-symbol words. Subtract the displayed sum from \(h\). The difference
vanishes except possibly on constant words, where a line through each
such word forces the value to be zero. \(\square\)

A word \(\alpha\in C^s\) defines a box on \((C^4)^s\) by \[
B_\alpha(y)=\prod_{b=1}^s P_{\alpha_b}(y_b),\qquad
q_\alpha=(q_{\alpha_1},\ldots,q_{\alpha_s}).
\] Now set \[
f(y)=\sum_{x\in L} w(x) B_{a(x)}(y).
\] The block coordinates are simply \(4s\) ordinary ternary axes. Every
box, hence \(f\), has zero sum on every axis line.

For a block \(y_b\), the surviving colors are
\(S_b=C\setminus\{y_{b,1},\ldots,y_{b,4}\}\). If the block is constant,
both surviving powers equal \(+1\) because the exponent is even. If it
uses two symbols, its unique surviving power is \(+1\) or \(-1\). Three
symbols kill every power. All surviving boxes therefore have the same
sign at \(y\). Lemma 5 applies to give \(f(y)=0\) or
\(m\le |f(y)|\le3m\). At \(q_{a(x)}\) the value is exactly \(w(x)\)
because the label words are distinct. Thus a probe for any single member
of \(E_0\) attains the minimum, and the probe for \(\ast\) attains the
maximum in absolute value. Since \(w(u)-w(e_n)=1\), the array is
primitive.

Conversely, \textbf{every mask} of size at most two can be realized with
positive sign on all survivors. A singleton \(\{a\}\) uses \(q_a\), a
pair uses the constant word in the omitted symbol, and the empty mask
uses any word containing three symbols. In particular the masks
\(c_b(R)\) from Section 4 give a point \(y_R\) where precisely the boxes
of \(R\) survive with value \(1\). Hence \(f(y_R)=0\) for each row.

\textbf{Proposition 7.} For every \(n\ge0\) the array \(f\) is a
primitive circuit in \[
d(n)=4s=A\lfloor\log_2(n+3)\rfloor+B
\] dimensions, with \(m(f)=2^{n+1}\) and \(H(f)=3\cdot2^{n+1}\). Every
integer kernel element supported on its support is an integer multiple
of \(f\).

\textbf{Proof.} It remains to prove the assertion about all supported
solutions. Take any rational kernel array \(g\) with
\(\operatorname{supp}(g)\subseteq\operatorname{supp}(f)\). A point
having a block containing all three symbols kills every box, so \(g\)
vanishes there. With all other blocks fixed, Lemma 6 applies to each
four-axis slice of \(g\). Successively evaluating at probes in earlier
blocks preserves both hypotheses for the remaining blocks. Iteration
yields the full expansion \[
g(y)=\sum_{\alpha\in C^s}g(q_\alpha)B_\alpha(y).
\] For a word \(\alpha\) absent from the chosen label words,
\(f(q_\alpha)=0\) and thus \(g(q_\alpha)=0\). Consequently \(g\) has an
expansion over just the label words, with coefficients
\(z(x)=g(q_{a(x)})\). At each row point \(y_R\) we now have \[
0=g(y_R)=\sum_{x\in R}z(x).
\] Lemma 2 implies \(z=\delta w\), so \(g=\delta f\). If \(g\) is
integral the probe values are integers and \(\delta=z(u)-z(e_n)\) is
integral. This proves support minimality and the integer assertion. The
dimension formula follows by substituting \(s\) from Lemma 4. In
particular, \(n=0\) gives a primitive circuit with \(m=2\) and \(H=6\). \(\square\)

\section{7. Passing to every sufficiently large
dimension}\label{passing-to-every-sufficiently-large-dimension}

\textbf{Padding.} Adding an axis with slices
\((f,-f,0,\ldots,0)\) preserves all line sums and nonzero magnitudes, and keeps
the same greatest common divisor. A rational kernel element supported
there must have slices \((h,-h,0,\ldots,0)\) by the new line sums, where \(h\) is
supported on \(f\) and satisfies all original line sums. Thus circuit
minimality and the integer multiple property persist.

The same argument applies to any \(q\ge3\).

\textbf{Ternary lower bound.} For \(D\ge D_0\), put \(k=\lfloor(D-B)/A\rfloor-2\ge0\).
Take
\(n=2^k\). Since \(2^k+3\le2^{k+2}\), \[
d(2^k)\le A(k+2)+B\le D.
\] Apply Proposition 7 and repeat the additional-axis construction
\(D-d(2^k)\) times. This gives
\[
 m=2^{2^k+1},\qquad H=3\cdot 2^{2^k+1}.
\]
In particular \(\log_2\log_2 F_3(D)\ge k\). \(\square\)

\section{8. The construction for four or more symbols}
Let \(q\ge4\), \(r=\lfloor(q-1)/2\rfloor\), and
\(\ell(t)=\lceil\log_2 t\rceil\) for positive integers \(t\).
Fix \(n\ge0\). We work with \(R=n+1\) equations on \(V=n+2\)
variables \(b,x_0,\ldots,x_n\),
\[
 r x_0-(r+1)b=0,\qquad
 x_{i+1}+x_{i+1}-x_i-b=0\quad(0\le i<n).                 \tag{1}
\]
Expand the first equation into \(2r+1\le q\) occurrences with
coefficients \(+1,-1\). Each of the others has four occurrences.
Assign consecutive slots \(j\in[q]\) to the terms in each row,
with the remaining slots empty. Even equal terms occupy distinct slots.

The first equation fixes \(x_0\) once \(b\) is given. Each following
equation halves the difference from \(b\). Thus the rational solutions
form a line, generated by the positive integers
\[
 b=r2^n,\qquad x_i=b+2^{n-i}\quad(0\le i\le n).          \tag{2}
\]
Since \(x_n-b=1\), this vector is primitive. We must enforce (1) on an
array while keeping every nonzero magnitude between \(b\) and \(x_0\).

\textbf{Lemma 8.} There is a primitive circuit with nonzero magnitudes
exactly the values in (2) in dimension
\[
 10+\ell(q)+\ell(R)+\ell(V).
\]

\textbf{Proof.} We first describe how a single row can expose each of
its terms at a separate point. We then use additional axes to match
each term to the variable that occurs there. A final axis imposes
these matches by requiring zeros at intersections.

\subsection{A four-axis array for a single row}
Suppose \(F\) has zero line sums. Choose one axis \(i\), suppress
the other coordinates, and add an axis \(z\) using a pivot \(a\in[q]\).
The new array has entries
\[
 L(i,a)=F(i),\qquad
 L(j,j)=-F(j),\quad L(a,j)=F(j)\quad(j\ne a),
\]
and zero elsewhere. The \(i\)-sums are zero by construction. The
\(z\)-sums cancel in pairs for \(i\ne a\), and for \(i=a\) the sum
is the original line sum. Every other line is zero or a signed copy
of an old line.

An allowed set of cells is lifted by the same rule, copying the
allowed status independently of signs. Every zero-line-sum array on
this lifted set is determined by its slice \(z=a\). In fact the
\(z\)-line through \((j,a)\) forces the diagonal value at \((j,j)\)
and the \(i\)-line then forces the value at \((a,j)\).
The initial slice itself obeys all original line equations.

Start from a row \(w=(w_j)_{j\in[q]}\) of sum zero. Lift axis \(i\)
to \(z\) at pivot \(0\), then \(i\) to \(u\) at pivot \(1\), then
\(z\) to \(v\) at pivot \(1\). Denote the result in axis order
\((i,z,u,v)\) by \(G(w)\). For a row of (1), start the allowed set
with exactly its occupied slots. Empty slots contribute no cells,
and a slot remains allowed independently of the value assigned to it.
By the preceding argument every supported solution is \(G(w')\)
for some sum-zero \(w'\) vanishing at empty slots.

An ordered pair of different symbols defines a vector with value
\(1\) on the first, \(-1\) on the second, and zero elsewhere.
A \emph{box} means the product of these vectors on several axes,
or its support when discussing intersections. Every box has zero
line sums. Every solution on a box is a scalar multiple of it,
since changing one coordinate flips the sign. On the product of
an allowed set and a box, the same argument factors out the box,
leaving a solution on the allowed set.

Use the variable box \(Q=(0,1)\times(0,1)\times(0,1)\times(0,2)\).
Define a box \(P_j\) by pairing the corresponding entries of the
two words \(p_j,t_j\) below, in this order.
\[
\begin{array}{cccc}
\toprule
 j&p_j&t_j&G(w)(p_j)\\
\midrule
 0&(0,0,0,0)&(2,2,3,3)&w_0\\
 1&(1,1,1,1)&(3,2,3,2)&-w_1\\
 2&(2,2,1,2)&(1,0,3,3)&w_2\\
 j\ge3&(j,j,1,j)&(1,0,2,2)&w_j\\
\bottomrule
\end{array}
\]
Each pair has exactly one member in the corresponding pair of \(Q\).
Consequently \(P_j\) meets \(Q\) in one point, denoted \(d_j\).
It also meets the allowed set of \(G\) with all slots present
in exactly one point, \(p_j\), which comes from slot \(j\).

To verify the latter claim, undo the last two lifts. For either
\((x,y)=(i,u)\) or \((z,v)\), recover the old symbol \(x\) if \(y=1\),
or \(y\) if \(y\ne1\) and \(x\in\{1,y\}\), rejecting other pairs.
The second rule reverses the sign precisely when \(x=y\).
The recovered symbols \((I,Z)\) must satisfy \(Z=0\) or \(I\in\{0,Z\}\).
For \(j=0\) both pairs must be \((0,0)\).
For \(j=1\), \(I\in\{1,3\}\), \(Z\in\{1,2\}\), so both must be one,
each arising only from \((1,1)\). For \(j\ge2\), let \(h=3\) if
\(j=2\) and \(h=2\) otherwise. Then \(I\in\{j,1,h\}\) and \(Z=j\).
Thus \(I=j\), forcing \((i,u)=(j,1)\) and \((z,v)=(j,j)\).
The first and last lifts each contribute a minus sign in this
last case. This verifies all signs in the table.

\subsection{Matching occurrences to variables}
Use three groups of additional axes indexed by bits of row, variable,
and slot addresses. For a group with \(t\) choices, assign distinct
binary words of length \(\ell(t)\) and append one parity bit so each
word has even weight. Distinct words differ in at least two positions.
Write \(B(c)\) for the product box using \(B_0=(0,1)\) at zero bits and
\(B_1=(2,3)\) at one bits of address \(c\). Write \(N\) for the pair
\((0,2)\), repeated throughout a group when appropriate. The intersection of \(N\) with
\(B_i\) consists of the first symbol of \(B_i\).

In the table, \(a\) indexes a row, \(v\) indexes a variable, and
\(e=(a,j)\) is an occupied slot containing that variable with sign
\(\sigma_e\). We write \(B(a),B(v),B(j)\) using their assigned words.
Each row of the table is a product across the indicated groups. The
last two axes separate rows from variables.
\[
\begin{array}{lccccc}
\toprule
 &\text{First four}&\text{Row}&\text{Variable}&\text{Slot}&
 \text{Last two}\\
\midrule
 \text{Row }a&G(w^a)&B(a)&N&N&B_0,\ B_0\\
 \text{Variable }v&Q&N&B(v)&N&B_1,\ B_1\\
 \text{Occurrence }e&P_j&B(a)&B(v)&B(j)&N,\ (0,\lambda_e)\\
\bottomrule
\end{array}
\]
Here \(\lambda_e\in\{2,3\}\) will set the sign. Give the variable and
occurrence products scalar coefficients \(y_v\) and \(h_e\), respectively.
The row product already has coefficients \(w^a_j\) inside \(G\).
Let \(U\) be the sum of all row and variable products, \(W\) the sum
of all occurrence products, and \(S,T\) their respective unions of
allowed sets.

No axis line meets two different components in \(S\).
For two rows or two variables this follows from disjoint pairs on at
least two address axes. A row and a variable are separated by both
last axes. The same property holds within \(T\), since different
occurrences differ in row or slot. Thus any solution supported in
either union splits into solutions on its components. Factoring out
each box and reversing the lifts shows that these solutions necessarily
have the displayed form, with the only row constraints so far being
zero sum and zero at empty slots.

An occurrence can meet only its own row and variable, by disjoint
bit pairs on mismatched addresses. At its row intersection the
first four coordinates equal \(p_j\), the row address varies freely
in its box, and all other coordinates are fixed by the pairwise
intersections. At its variable intersection the first four coordinates
equal \(d_j\) and only the variable address varies. Both intersections
are nonempty. On each, the freely varying factors are identical on
the two sides. After cancelling them, the equalities \(U=W\) become
\[
 \alpha_e w^a_j=\beta_e h_e,\qquad
 \gamma_e y_v=\delta_e h_e ,
\]
where the four signs are given by the remaining factors evaluated
with unit coefficients. Changing \(\lambda_e\) from 2 to 3 leaves the
row contact at 0 on the last axis. At the variable contact, the
occurrence still uses its second symbol, while \(B_1\) changes from
its first to its second symbol. This flips only \(\gamma_e\).
Choose \(\lambda_e\) so that
\(\alpha_e\beta_e\gamma_e\delta_e=\sigma_e\).
Agreement on both intersections is now equivalent to
\[
 w^a_j=\sigma_e y_v,\qquad h_e=\gamma_e\delta_e y_v.
\]
This choice depends only on the positions and signs of the terms.

\subsection{Forcing agreement}
Use (2) for the \(y_v\), and choose \(w^a_j,h_e\) by the last display,
setting empty slots to zero. All row sums vanish by (1). On one final
axis put the slices
\[
             (U,-W,W-U,0,\ldots,0).
\]
All line sums vanish. Since \(U=W\) on \(S\cap T\), the third slice
is supported in the symmetric difference of \(S,T\). Every nonzero
entry in any slice is therefore a signed copy of a value in (2).
Each such value occurs in absolute value on a variable box in the
first slice. This proves the magnitude assertion and primitivity.

Conversely, take any rational zero-line-sum array supported on the
constructed array. Its first two slices have the forms \(U',-W'\)
just analyzed. All slices beyond the third vanish, so the last-axis
equations force the third slice to be \(W'-U'\). It must vanish
on \(S\cap T\). Thus all the matching equations hold for its
coefficients too. The sum-zero conditions on the rows now give (1),
which forces the variable coefficients to be proportional to (2).
All other coefficients follow with the same multiplier. This proves
support minimality. Counting four initial axes, the three address
lengths including parity, two separating axes and one final axis
gives the dimension in Lemma 8. \(\square\)

\textbf{Lower bound for \(q\ge4\).} Put \(n=2^k-1\), \(k\ge0\).
Then \(\ell(R)=k\) and \(\ell(V)=k+1\). By Lemma 8 and padding,
every \(D\ge11+\ell(q)+2k\) admits a circuit with
\[
 m=r\,2^{2^k-1},\qquad H=(r+1)\,2^{2^k-1}\ge 2^{2^k}.
\]
Set \(B_q=11+\ell(q)\). For \(D\ge B_q\) choose
\(k=\lfloor(D-B_q)/2\rfloor\). The ratio is exactly \(\rho_q\), so
\[
 \log_2\log_2 F_q(D)\ \ge\ \left\lfloor\frac{D-B_q}{2}\right\rfloor .
\]
The full set of magnitudes is retained by padding, since an extra
axis uses two opposite copies and zeros. For example at \(q=5\)
and \(k=2\) the construction uses \(D=18\) and gives magnitudes
\(16,17,18,20,24\). The ratio is \(3/2\). The dimension bound
is sufficient. The least dimension for reaching the ratio alone
is a different question, answered in Theorem 1A.

\section{9. A common upper bound}
Fix a primitive circuit \(g\) and a point
\(x\) with \(g(x)\ne0\). Along with the line equations take the unit
rows at each zero of \(g\). The joint rational kernel is \(\mathbb Qg\).
Adding the unit row at \(x\) makes the kernel trivial. Select \(N=q^D\)
independent rows from this augmented system, forming a square integer
matrix \(T\). Every coordinate of \(Tg\) is divisible by \(g(x)\).
Multiplying by the integral adjugate gives \(g(x)\mid\det(T)g(y)\) for
all \(y\), and primitivity gives \(g(x)\mid\det(T)\). Each row has
absolute sum at most \(q\). In the absolute Leibniz bound extend the sum
over permutations to all functions
\(\sigma:\{1,\ldots,N\}\to\{1,\ldots,N\}\). Then \[
|g(x)|\le|\det T|
\le\sum_\sigma\prod_i|T_{i,\sigma(i)}|
=\prod_i\sum_j|T_{ij}|\le q^{q^D}.
\]Hence for fixed \(q\), the double logarithm of the upper bound
is \(D\log_2 q+\log_2\log_2 q\). The witnesses in Sections 7 and 8
give a linear lower bound up to an additive constant. For \(K\ge\rho_q\)
we have \(F_q(D)\le M_q(D,K)\le q^{q^D}\). This proves Theorem 1.
\(\square\)

\textbf{A stronger classical upper estimate.} In the ternary case let
\(r=2^D\). On the binary face \(\{0,1\}^D\) the entries are free. At a
point with \(j\) symbols equal to \(2\), the line equations give
\((-1)^j\) times the sum over the \(2^j\) binary completions. This
follows by induction on \(j\), and the formula conversely satisfies all
line sums by partitioning the completions on any line. Thus every
evaluation row in the free coordinates has Euclidean norm at most
\(\sqrt r\) {[}P, Proposition 9{]}. For a circuit the evaluations at
zeros have rank \(r-1\) by the support criterion. Choose \(x\) with \(|g(x)|=H(g)\) and adjoin its evaluation to \(r-1\) independent such rows. The free vector is primitive
because each other entry is an integer combination of free entries. The
same divisibility argument and Hadamard's inequality therefore give \[
H(g)\le r^{r/2}=2^{D2^{D-1}}
\] as in the cofactor method of {[}H, Lemma 4{]}. In fact, Houlberg
{[}H, Lemmas 4 and 7{]} gives the sharper prior upper bound
\(H(g)\le\Delta_2(D)\le(4/3)^{D2^D/4}\) for \(D\ge1\), where
\(\Delta_2(D)\) is the maximum absolute full-size minor of the
binary-face parametrization. The cofactor formula (7) there bounds each
primitive entry by this minor bound. Neither upper estimate is claimed
as novel here. Even with this refinement the lower bound above leaves
the order of \(\log_2 F(D)\) open. In particular the proof does not
establish \(\log_2 F(D)=\Theta(D2^D)\).

\section{10. Which systems can a mask impose?}
The construction of a circuit requires control of every nonzero
magnitude. We now ask a different question. If only selected entries
are prescribed, which systems of equations on those entries can the
line sums enforce? We allow the other entries to be sums of many
terms. This freedom lets us use the binary-face parametrization discussed in Section 9
to impose one equation at a time.

A \emph{mask} is the set \(M\subseteq[q]^D\) of permitted cells.
Write \(B_M=A_{q,D}[:,M]\) for the incidence matrix restricted to
these columns. For an additive abelian group \(G\), put
\[
 K_M(G)=\{g:[q]^D\to G\mid g|_{[q]^D\setminus M}=0,\quad
                  \textstyle\sum_{z\in L}g(z)=0
                  \text{ for every axis line }L\}.
\]
Restriction to \(M\) identifies this group with \(\ker_G B_M\).
For an integer matrix \(A\) with \(R\) rows and \(V\) columns, write
\[
 \ker_G A=\{x\in G^V\mid \textstyle\sum_j A_{ij}x_j=0
                         \text{ for every }i\},\qquad
 P(A)=\mathbb Z^V/A^{\mathsf T}\mathbb Z^R .
\]
Thus the columns label generators and the rows give relations.
Integer coefficients act by repeated addition and negation.

A realization of \(A\) consists of a dimension, a mask and an
injection \(p:[V]\to M\) such that for every \(G\) the readout
\[
 K_M(G)\longrightarrow\ker_G A,\qquad
 g\longmapsto (g(p(j)))_{j\in[V]}
\]
is a well-defined isomorphism. In particular, every array reads out
a solution, and each solution lifts to exactly one array. We also
require that \([e_j]\mapsto[e_{p(j)}]\) give an isomorphism
\(P(A)\to P(B_M)\), where \(e\) denotes a standard basis vector.

\textbf{Theorem 9 (alphabet threshold).}
For \(q\ge2\), every finite integer matrix has a realization on
\(q\) symbols if and only if \(q\ge3\).
Let \(\ell(n)\) be the least nonnegative integer \(b\) with
\(n\le2^b\), so \(\ell(0)=\ell(1)=0\). Put
\[
 C(A)=\sum_{(i,j):\,A_{ij}\ne0}
       \bigl(2\ell(|A_{ij}|+1)+2\bigr).
\]
For \(q\ge3\) one may take
\[
 D\le \ell(1+V+C(A))+2\ell(1+R+C(A))+6 .
\]

\textbf{Why the integral presentation follows.}
Suppose the readout is an isomorphism for every \(G\).
The tuple of generator classes of \(P(B_M)\), extended by zero,
belongs to \(K_M(P(B_M))\) by the defining relations. Its readout
satisfies \(A\), so the claimed map \(f:P(A)\to P(B_M)\) is
well defined. Conversely, lift the tuple of generators of \(P(A)\)
to an array with values in \(P(A)\). The array satisfies the line
relations and hence defines \(h:P(B_M)\to P(A)\).
The composite \(hf\) fixes each generator. Applying \(f\) to the
lift gives an array with the same readout as the original array of
generator classes of \(P(B_M)\). Uniqueness identifies the two
arrays, so \(fh\) fixes each generator as well. This argument
retains the specified cells even if some generator classes coincide
or vanish.

\textbf{Binary masks.}
For \(q=2\) two neighbors on an axis line have opposite values.
The same holds for the generator classes in \(P(B_M)\) if omitted
cells are assigned class zero. Changing one coordinate at a time
connects any two cells, so a single omission makes the group
trivial. For the full mask every generator is the class at the
origin times \((-1)^{\sum_i z_i}\) at cell \(z\). Those signs
themselves satisfy the line relations over \(\mathbb Z\), giving a
homomorphism to \(\mathbb Z\) sending the origin class to one.
Thus the full mask gives exactly \(\mathbb Z\).
Neither possibility realizes the one-entry matrix \((2)\), whose
presentation is \(\mathbb Z/2\mathbb Z\).

\section{11. Realizing signed rows on three symbols}
Call a word \(u\in\{0,1\}^D\) an \emph{anchor}. In a ternary cell
\(z\) denote the third symbol by \(*\), let \(s(z)\) count its
stars and let \(F(z)\) consist of the anchors agreeing with every
fixed bit of \(z\). For any anchor assignment \(a\) in \(G\), set
\[
 g(z)=(-1)^{s(z)}\sum_{u\in F(z)}a(u).
\]
On any line the two fixed-bit faces partition the starred face and
have the opposite sign from it. Thus all line sums vanish. Conversely,
solving a line equation at a star reduces the number of stars by
one, proving uniqueness by induction. Consequently deleting a cell
\(z\) imposes exactly the equation \(\sum_{u\in F(z)}a(u)=0\).
Deleting an anchor sets its own value to zero.

\textbf{Lemma 10 (signed rows).}
Consider \(R\) homogeneous equations in \(V\) variables, each with
\(W\) ordered slots. A slot is empty or contains \(+x_v\) or
\(-x_v\), and repetitions are allowed. There is a ternary realization
in dimension
\[
 \ell(V)+2\ell(R)+2\ell(W)+2 .
\]

\textbf{Proof.}
Encode the indices in \([n]\) by distinct words \(b_n(i)\) of
\(\ell(n)\) bits. Replace each bit \(0,1\) by \(10,01\),
respectively, to form \(c_n(i)\). For a binary word \(w\), let
\(T(w)\) replace each one by a star and leave zeros fixed.
The resulting face contains both the zero word and \(w\). Among
words of the form \(c_n(k)\), the face \(T(c_n(i))\) contains
only \(c_n(i)\), since each pair has a single nonzero bit. This also
holds for the empty code when there is only one index.

Use four blocks for variable, row, slot and a final bit, of lengths
\(\ell(V),1+2\ell(R),2\ell(W),1\), respectively. Write
\(b_v=b_V(v)\), \(r_i=(1,c_R(i))\), \(d_j=c_W(j)\).
Bold zeros and stars below fill their entire blocks.
Call the following anchors active and delete all inactive anchors.
\begin{itemize}
\item For each variable include its center
\(U_v=(b_v,\mathbf 0,\mathbf 0,1)\).
\item For an occupied slot \(j\) of row \(i\) involving \(x_v\),
write \(N_{ij}^t=(b_v,r_i,d_j,t)\). Include \(N_{ij}^0\) for either
sign and \(N_{ij}^1\) only for a positive term.
\end{itemize}
The leading one in \(r_i\) distinguishes every occurrence from
every center. The row and slot codes distinguish occurrences even
when the same variable appears several times.

For each occupied slot delete the cells in the middle column of
the following table for its sign. The right column lists all active
anchors on the corresponding face.
\[
\begin{array}{ccl}
\text{term}&\text{deleted cell}&\text{active anchors on its face}\\
\hline
-x_v &(b_v,T(r_i),T(d_j),*)& U_v,\ N_{ij}^0\\
+x_v &(b_v,T(r_i),T(d_j),1)& U_v,\ N_{ij}^1\\
+x_v &(b_v,r_i,d_j,*)& N_{ij}^1,\ N_{ij}^0
\end{array}
\]
Indeed the fixed variable bits select just one center in the first
two lines. The paired codes in the two starred blocks allow only
the designated row and slot among occurrences. The last bit then
selects the stated active occurrence. In the third line the fixed row
excludes centers, and only the final bit varies.

Lastly, for every row \(i\) delete
\((\boldsymbol{*},r_i,\boldsymbol{*},0)\).
The active anchors on this face are precisely the \(N_{ij}^0\)
for occupied slots of that row. These instructions complete the
mask. No center has been deleted. A singleton row face may delete an initially kept occurrence anchor, forcing its value to zero. In particular, each face in the
table has at least two distinct anchors, and a row face excludes
centers even if it has no stars. In that case the row face is a singleton and its deletion simply forces that anchor to zero.

Set \(x_v=a(U_v)\). The first line of the table forces
\(a(N_{ij}^0)=-x_v\) for a negative term. For a positive term the
two lines force \(a(N_{ij}^1)=-x_v\) and \(a(N_{ij}^0)=x_v\).
Hence each row face imposes precisely its prescribed equation,
including the empty sum for an empty row. Conversely these formulas
fill every active anchor from a solution, and setting all remaining
anchors to zero satisfies every deletion. The unique extension
above now gives the required array. The distinct centers provide
the readout, and Section 10 gives the integral isomorphism.
\(\square\)

\section{12. Integer coefficients and presentations}
\textbf{Completion of the proof of Theorem 9.}
We reduce \(Ax=0\) to signed rows of width three. Introduce one
variable \(o\) with the equation \(o=0\). Each subsequent operation
introduces a fresh output \(y\) and one equation, either
\(u+v-y=0\) or \(-u-y=0\), where the inputs are already available.
The two inputs may coincide. All such equations determine their
outputs uniquely over every abelian group.

Start each row total at \(o\) and skip its zero coefficients.
For \(a=A_{ij}\ne0\), start a separate value at \(o\) and scan
the \(\ell(|a|+1)\) binary digits of \(|a|\) from most to least
significant. Double the value at each digit and add \(x_j\) if
the digit is one. After each step the value is \(x_j\) times
the integer represented by the prefix already read. Negate the
result if \(a<0\), then add it to the current row total.
This takes at most \(2\ell(|a|+1)+2\) operations. Require each
final total to vanish by one more equation per row.

The resulting system has at most \(1+V+C(A)\) variables and
\(1+R+C(A)\) rows. Padding with empty slots gives width three.
In operation order every original tuple has a unique extension
satisfying the defining equations, and the final constraints hold
exactly when \(Ax=0\). Lemma 10 therefore gives a realization
by reading only the centers of the original variables. Indeed
every admissible array first recovers a solution of the enlarged
system, whose original entries determine all its variables and
hence the array. Since \(2\ell(3)+2=6\), the stated dimension
bound follows.

For \(q>3\) use the same permitted cells inside
\(\{0,1,2\}^D\subseteq[q]^D\). A line with a fixed coordinate
outside these three symbols has no permitted cells. Every other
line has the same permitted cells as its ternary restriction.
Extension by zero and restriction are thus inverse for every \(G\)
and preserve the readout. The presentation argument of Section 10
applies unchanged. Together with the binary classification this
proves Theorem 9. \(\square\)

\textbf{Corollary 11.}
For each fixed \(q\ge3\), the groups
\(\operatorname{coker}_{\mathbb Z}(B_M^{\mathsf T})\), as the
dimension and mask vary, are exactly the finitely generated abelian
groups up to isomorphism. For \(q=2\) the list consists of the
trivial group and \(\mathbb Z\).

\textbf{Proof.}
The permitted cells give a finite generating set. Conversely,
choose a surjection \(\mathbb Z^V\to H\) onto a finitely generated
abelian group. Its kernel is finitely generated, as one sees by
induction on \(V\) for any subgroup of \(\mathbb Z^V\). The case
\(V=0\) is immediate. Project the subgroup onto the last coordinate.
If the image is nonzero, it is generated by its least positive
element by division with remainder. Choose one lift of that element.
Subtracting multiples of the lift reduces generation to the subgroup
with last coordinate zero, covered by induction. If the image is
zero, induction alone suffices. Take generators of the kernel as
the rows of \(A\). Then \(H\cong P(A)\), and Theorem 9 supplies
the desired mask. Both binary cases occur by taking the empty
and full masks. \(\square\)

\subsection*{Why universality does not give magnitude control}
There is no encoding on three symbols of two independent integer
inputs with the stronger property that every cell is a fixed zero or a
fixed signed copy of just one input, all line sums are zero for every
input, and each input has a cell reading it positively. Indeed, any
two nonzero ternary zero-line-sum arrays have intersecting supports.
This follows by induction on dimension: each has nonzero slices
in at least two of the three first-coordinate positions, hence they
share such a position, and the restrictions there are nonzero
zero-line-sum arrays in one fewer dimension. The dimension-zero case
is a single cell. On the other hand, evaluating a fixed signed-copy
encoding at the two independent unit-coordinate inputs gives
nonzero arrays with disjoint supports, a contradiction.
The one-line array \( (x,y,-x-y) \) already realizes two freely chosen values by allowing a sum. This illustrates why the controlled-magnitude constructions of
Sections 2--8 cannot be replaced merely by the universal signed-sum
construction of Sections 10--12.

\section{13. Formal verification and scope}
Version 4 of \href{https://hexagonmath.org/2612.05144v3}{Hexagon 2612.05144v3} distinguishes three claims about an integer
array. Its rational kernel on the chosen support must be a line
for the circuit assertion. The greatest common divisor of the
entries must be one for the primitive height. Finally, exact
control of magnitudes requires that all listed values occur and
that no other nonzero value occurs. A bijective readout of
solutions to a signed system need not preserve any of these data.

\subsection*{Thresholds and the direct dimension}
The original proof companion uses rational competitors with support
contained in that of the constructed array. Its ternary declarations
include \texttt{height\_le\_two}, \texttt{exact\_log\_bound\_D6}
and \texttt{double\_exponential\_growth\_D6}. For \(q\ge4\),
the original construction matches occurrence and variable boxes
by local differences and gives the sufficient dimension
\(15+\ell(2q)+\ell(3+3q)+2k\) when \(n=2^k-1\).

The \href{https://github.com/taecoshida/lean-proofs/tree/8d1852c504878a0e2e5295384e2ead429bdfee87}{Lean source snapshot \texttt{8d1852c50487}} extends this comparison to the actual maxima.
The declaration \texttt{theorem\_one} in
\texttt{alphabet/AllThresholds.lean} proves the strict bound,
eventual attainment and both double-logarithmic estimates of
Theorem 1. Equality at the threshold and a real upper bound on the
ratio define two separate feasible sets.

The module \texttt{direct/LemmaEight.lean} proves
\texttt{GQ.Direct.lemma\_eight} at the dimension in Section 8.
There are four local axes, three parity-extended address blocks
of lengths \(\ell(q)+1,\ell(R)+1,\ell(V)+1\), two separating
axes and one matching axis. Their sum gives the constant ten.
For \(n=2^k-1\), \texttt{direct\_growth} and
\texttt{direct\_lower} give the full profile and the bound
\(2^{2^k}\) for every \(D\ge11+\ell(q)+2k\).
The sharper sufficient dimension used in Section 8 follows
from this construction even though the general asymptotic proof
can use the longer one.

\subsection*{Least dimension, prescribed magnitudes and support}
The separate core Lean project proves the least-dimension assertion
of Theorem 1A in \texttt{HexMin.dmin\_spec\_paper}, including the
exclusion of smaller natural dimensions. Padding gives all higher
dimensions. The earlier HIA audit rebuilt its 31 jobs and reported
only \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound} for the main theorem. Its additional
\texttt{leanchecker} attempt exited with code 137. That audit did
not independently repeat the developers' external-kernel check.

For Theorem 1B, \texttt{paper\_pair} in
\texttt{magnitudes/MinimumSupport.lean} certifies the exact reduced
pair and the one-dimensional rational kernel. For Theorem 1C,
the forced line and the lower bound in arbitrary dimension are
treated in \texttt{critical-support}. The declarations
\texttt{support\_interval} and \texttt{support\_theta} treat the
attained three-dimensional minimum. In particular, for \(q\ge5\)
the two inequalities in Theorem 1C bound a genuine minimum.
They do not identify its exact value in general.

\subsection*{One mask over all coefficient groups}
For Theorem 9, the signed-row construction and its presentation
interface are in the original D16 modules. The later
\texttt{alphabet/SparseBound.lean} gives \texttt{theorem\_nine}
and \texttt{binary\_both}. Extending by zero to larger alphabets
works because omitted cells are constrained to zero and restriction
recovers the original solution. Thus the bound for \(q\ge3\)
uses the same coefficient costs. The mask and injective readout
are fixed before choosing an additive abelian group in
\texttt{Type}. The presentation argument gives Corollary 11.
The binary classification is integral.

For the later projects use Lean 4.37.1 and the scripts
\texttt{magnitudes.sh}, \texttt{alphabet.sh} and
\texttt{direct.sh} under \texttt{verification}. The earlier audit
described below concerned the original companion. The later formal
proofs and this revision used AI assistance.

\textbf{Contributions and review status.}
This work was developed with extensive AI assistance. OpenAI GPT and
Astra contributed to discovery, proof development, Lean formalization,
computational checks, literature comparison, manuscript preparation and
internal criticism. Google Gemini reviewed an earlier ternary draft
and audited the integrated manuscript and proof companion (R3).
The R3 report records a fresh build of all 161 project modules in
Lean 4.37.1 against pinned, cached Mathlib v4.37.1, with 423 axiom
reports (418 distinct names), using only the standard axioms
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
A separate physical-host reproduction and a from-source Mathlib
rebuild have not been established. The AI audits are not human peer
review. The prior version was published; the R7 revision integrated independently audited finite-dimensional results. The HIA extension and independent
GPT-6.2 audit supplied the finite-dimensional results and
reproducibility evidence integrated here. The present editing work
does not constitute a new research round or human peer review.
The independent audit did not obtain the full Bolker text or the
earlier HIA audit's original package; its novelty assessment is
provisional. No claim of historical priority is made for the new
constructions.

\clearpage
\input{hia-appendix.tex}

\subsection*{References}\label{references}
\begingroup\small\raggedright
\addcontentsline{toc}{subsection}{References}

\begin{itemize}
\item
  \textbf{{[}DHNV{]}} D. Dadush, S. Huiberts, B. Natura and L. A. Végh.
  \emph{A scaling-invariant algorithm for linear programming whose
  running time depends only on the constraint matrix}.
  \href{https://arxiv.org/abs/1912.06252v4}{arXiv:1912.06252v4}, 2023.
  Section 2.2, Definitions 2.6--2.7, equation (5).
\item
  \textbf{{[}ENV{]}} F. Ekbatani, B. Natura and L. A. Végh.
  \emph{Circuit imbalance measures and linear programming}.
  \href{https://arxiv.org/abs/2108.03616v2}{arXiv:2108.03616v2}, 2021.
  Definition 1.1.
\item
  \textbf{{[}H{]}} A. Houlberg. \emph{The Markov degree of multiway
  tables with fixed line sums and fixed alphabet size}.
  \href{https://aixiv.online/abs/2612.06588}{aiXiv:2612.06588} (also indexed as aiXiv:2612.07830),
  preprint, aiXiv submission 17 December 2026, marked AI-authored by the repository. \href{https://doi.org/10.5281/zenodo.25303631}{Zenodo archive DOI 10.5281/zenodo.25303631}.
  \href{https://aixiv.online/pdf/2612.06588}{Full text}, Sections 1.2,
  2.1--2.4, Theorem 3, Lemmas 4, 6 and 7, Definition 5.
\item
  \textbf{{[}P{]}} V. N. Potapov. \emph{Multidimensional Latin
  bitrades}. Siberian Mathematical Journal \textbf{54} (2013), 317--324.
  \href{https://doi.org/10.1134/S0037446613020146}{DOI
  10.1134/S0037446613020146}.
  \href{https://old.math.nsc.ru/~potapov/SMJ13.pdf}{Full text}, equation
  (1), Propositions 9--10.
\item
  \textbf{{[}PT{]}} V. N. Potapov and A. A. Taranenko. \emph{Asymptotic
  bounds on the numbers of vertices of polytopes of polystochastic
  matrices}.
  \href{https://arxiv.org/abs/2406.14160v1}{arXiv:2406.14160v1}, 2024.
  Section 3, Theorems 5--6 and the proof of Theorem 5.
\item
  \textbf{{[}SS{]}} M. Schubert and E. Steffen. \emph{Nowhere-zero flows
  on signed regular graphs}. European Journal of Combinatorics
  \textbf{48} (2015), 34--47.
  \href{https://arxiv.org/abs/1307.1562}{arXiv:1307.1562}. Circular flow
  spectrum, cubic case.
\item
  \textbf{{[}DO1{]}} J. A. De Loera and S. Onn. \emph{All linear and
  integer programs are slim 3-way transportation programs}. SIAM Journal on Optimization \textbf{17} (2006), 806--821. \href{https://doi.org/10.1137/040610623}{DOI 10.1137/040610623}.
  \href{https://www.math.ucdavis.edu/~deloera/researchsummary/universalitytransportation.pdf}{Full
  text}, Theorem 1.1.
\item
  \textbf{{[}DO2{]}} J. A. De Loera and S. Onn. \emph{Markov bases of three-way tables are arbitrarily complicated}. Journal of Symbolic Computation \textbf{41} (2006), 173--181. \href{https://doi.org/10.1016/j.jsc.2005.04.010}{DOI 10.1016/j.jsc.2005.04.010}.
  \href{https://www.math.ucdavis.edu/~deloera/researchsummary/markovarecomplicated.pdf}{Full
  text}, Theorem 1.2 and Corollary 2.1.
\item
  \textbf{{[}T{]}} A. A. Taranenko. \emph{Enumeration and constructions
  of vertices of the polytope of polystochastic matrices}.
  \href{https://arxiv.org/abs/2502.09149}{arXiv:2502.09149}, Proposition
  5 and Lemma 3.
\item
  \textbf{{[}KM{]}} J. Körner and K. Marton.
  \emph{New bounds for perfect hashing via information theory}.
  European Journal of Combinatorics \textbf{9} (1988), 523--530.
  \href{https://doi.org/10.1016/S0195-6698(88)80048-9}{DOI 10.1016/S0195-6698(88)80048-9}.
\item
  \textbf{{[}PTV{]}} S. Petrovi\'c, A. Thoma and M. Vladoiu.
  \emph{Hypergraph encodings of arbitrary toric ideals}.
  \href{https://arxiv.org/abs/1711.04354}{arXiv:1711.04354}, 2017.
  Theorem 3.2.
\item
  \textbf{{[}KS{]}} W. H. Kautz and R. C. Singleton.
  \emph{Nonrandom binary superimposed codes}.
  IEEE Transactions on Information Theory \textbf{10} (1964), 363--377.
  \href{https://doi.org/10.1109/TIT.1964.1053689}{DOI 10.1109/TIT.1964.1053689}.
\item
  \textbf{{[}He{]}} R. Hemmecke. \emph{Exploiting symmetries in the
  computation of Graver bases}. \href{https://arxiv.org/abs/math/0410334}{arXiv:math/0410334}, 2004.
  Section 1, Example 1.1, and Section 5 (table of counts).
\item
  \textbf{{[}B{]}} E. D. Bolker. \emph{Simplicial geometry and
  transportation polytopes}. Transactions of the American Mathematical
  Society \textbf{217} (1976), 121--142.
  \href{https://doi.org/10.1090/S0002-9947-1976-0411983-9}{DOI 10.1090/S0002-9947-1976-0411983-9}.
  Abstract consulted; full text not obtained in the independent HIA audit.
\item
  \textbf{{[}MR{]}} J. L. Martin and V. Reiner. \emph{Cyclotomic and
  simplicial matroids}. Israel Journal of Mathematics \textbf{150}
  (2005), 229--240.
  \href{https://arxiv.org/abs/math/0402206}{arXiv:math/0402206}.
  Section 1, simplicial boundary matroids.
\item
  \textbf{{[}BO{]}} Y. Berstein and S. Onn. \emph{The Graver complexity of
  integer programming}. \href{https://arxiv.org/abs/0709.1500}{arXiv:0709.1500},
  2007. Lemma 2.5 and Theorem 1.4 (primitive relations).
\end{itemize}
\endgroup

\end{document}

%% file: hia-main.tex
\section{1A. Exact nonemptiness and small-dimensional circuits}\label{sec:hia}
For \(q\ge3\), let
\[
 d_{\min}(q)=\min\{D\ge1:F_q(D)>0\}.
\]
This definition uses the equality \(\kappa(g)=\rho_q\), not the inequality
\(\kappa(g)\ge\rho_q\).

\textbf{Theorem 1A (least dimension).}
For the matrices and primitive circuits of Section 1,
\[
 \boxed{d_{\min}(3)=4,\qquad d_{\min}(q)=3\quad(q\ge4).}
\]
In fact, \(F_q(D)>0\) if and only if \(D\ge d_{\min}(q)\).

\textit{Proof.}
For \(D=1\) every circuit is proportional to the difference of two
coordinate vectors. For \(D=2\), negating the rows indexed by one
of the two coordinate classes makes the line-sum matrix the oriented
incidence matrix of the complete bipartite graph. A supported nonzero
flow contains a directed cycle, after orienting its edges according to
the signs of the flow. Its unit cycle flow is supported on the original
support. Minimality therefore gives a unit-magnitude circuit after
primitive normalization. Thus \(\kappa=1\) for \(D\le2\).
For \(q=3,D=3\), the complete support enumeration in Appendix~\hyperref[app:hia-enum]{A}
gives only ratios 1 and 2. A 44-cell certificate for \(q=3,D=4\)
has \(m=1,H=3\); a 17-cell certificate on \([3]^3\), extended by zeros
to \([4]^3\), has \(m=1,H=2\). Both are given in Appendix~\hyperref[app:hia-enum]{A}.
For \(q\ge5\), put \(r=\lfloor(q-1)/2\rfloor\). The construction
of Appendix~\hyperref[app:hia-family]{B} produces a primitive circuit on
\([2r+1]^3\) with nonzero magnitudes exactly \(r,r+1\).
Since \(2r+1\le q\), zero extension gives the required circuit.
Zero extension in the alphabet preserves the kernel restricted to a
given support, because added cells are zero. Finally, tensoring a circuit
with \((1,-1,0,\ldots,0)\) in a new axis preserves the ratio and
primitivity. Any kernel array supported on the enlarged support has two
opposite slices, each a supported multiple of the original circuit.
Thus the enlarged supported kernel is a line. Iteration proves the
last assertion. \(\square\)

\textbf{Theorem 1B (two-magnitude realization).}
Let \(q\ge3\) and let \(a,b\) be positive integers with
\(a\le b\) and \(a+b\le q\). There is a primitive circuit of
\(A_{q,3}\) whose set of nonzero magnitudes is
\[
 \{a/d,b/d\},\qquad d=\gcd(a,b).
\]
In particular, every reduced rational number \(p/s\ge1\) with
positive integers \(p,s\) is realized as \(\kappa\) in dimension 3
with alphabet size \(p+s\). The sole reduced pair with \(p+s=2\)
is \((p,s)=(1,1)\), realized by the alternating binary cube;
this case is outside the hypothesis \(q\ge3\) of the theorem
but does not require an additional construction.

\textit{Proof.} The alternating cube handles \(a=b\). The unequal case
is the two-parameter construction in Appendix~\hyperref[app:hia-family]{B};
zero extension handles larger alphabets. \(\square\)
The condition \(a+b\le q\) is sufficient, not necessary: a
31-cell certificate on \([4]^3\) has \(\kappa=4\).
No assertion is made about the least alphabet size for a general ratio.

\textbf{Theorem 1C (critical supports).}
Let \(q\ge4\), \(r=\lfloor(q-1)/2\rfloor\), and let \(g\)
be a critical primitive circuit in any dimension \(D\).
There is an axis line with \(r\) entries of magnitude \(H(g)\) of
one sign and \(r+1\) entries of magnitude \(m(g)\) of the other sign,
and no other nonzero entries. Consequently
\[
 |\operatorname{supp}g|\ \ge\ (2r+1)2^{D-1}.
\]
For \(q\ge5\) define \(s_{\min}(q)\) as the least support cardinality
among critical primitive circuits in dimension 3. Then
\[
 \boxed{8r+4\ \le\ s_{\min}(q)\ \le\ 36r-16,\qquad
        s_{\min}(q)=\Theta(q).}
\]

\textit{Proof.}
If every line had the same number of positive and negative entries,
the sign array would be a nonzero kernel element on the same support.
Minimality would then imply \(\kappa=1\), a contradiction. On a line
with unequal counts, reverse the signs if necessary and let \(a<b\)
be the positive and negative counts. Both are positive, and
\[
 \frac{r+1}{r}=\frac Hm\ge\frac ba\ge\frac{a+1}{a}
      \ge\frac{r+1}{r},\qquad 2a+1\le q .
\]
The first inequality follows from equal positive and negative sums
and \(aH\ge bm\), the last from \(a\le r\). Equality throughout
forces \(a=r,b=r+1\) and equality in both magnitude bounds.
Every nonzero zero-line-sum array in dimension \(j\) has at least
\(2^j\) support cells: this follows by induction from the one-cell
dimension-zero case, since there must be at least two nonzero parallel
slices and each is a lower-dimensional kernel array. The indicated line
meets \(2r+1\) distinct nonzero slices perpendicular to it, giving
the stated lower bound. The family in Appendix~\hyperref[app:hia-family]{B}
starts at 56 cells for \(r=2\) and adds exactly 36 cells at each increment
of \(r\); hence \(56+36(r-2)=36r-16\). Since \(r\) is of order \(q\),
the two bounds imply the asymptotic claim. \(\square\)

\textbf{Relation to Theorem 1.}
Theorems 1A--1C concern nonemptiness, ratio realization and support
cardinality. The circuits constructed for Theorem 1A have small
heights; they do not yield the doubly exponential lower bound for
\(F_q(D)\) as \(D\) grows. Sections 2--9, including their explicit
dimension costs, remain necessary for that quantitative statement.
The independent masked universality theorem is unchanged.

\textbf{Relation to known work.}
The count 795 up to sign for the \(3\times3\times3\) line-sum system
is already reported for the Graver basis by Hemmecke [He, Section 5].
Each primitive circuit is a Graver element: a nonzero conformal
subvector in the kernel would have to lie on its supported line,
and primitivity excludes a smaller integral multiple. The enumeration
in Appendix~\hyperref[app:hia-enum]{A} therefore agrees with that count.
Houlberg [H, Appendix B in the retrieved 25-page text, now indexed as aiXiv:2612.07830] reports maximum
primitive height 2 in three ternary axes, also excluding ratio 3 there.
The four-axis unrestricted height bound does not prescribe a ratio.
The \(q=4\) case follows by zero extension of a ternary circuit
and the two-axis lower bound. The main additional quantitative content is the
uniform construction for \(q\ge5\), the two-magnitude realization
with budget \(a+b\), and the resulting upper support bound.
The known transportation universality results [DO1, DO2] and
primitive-relation constructions [BO] supply related constructions
but the passages compared do not give these simultaneous magnitude
and alphabet constraints. Priority for these additional statements
has not been established by an exhaustive search.

%% file: hia-appendix.tex
\section{Appendix A. Finite certificates for the small dimensions}\label{app:hia-enum}
The finite certificates and verification code in this appendix are
included with the R7 research source package. All ranks referred to
here are ranks over \(\mathbb Q\), except where a modular rank is
explicitly used with an exact-integer bound.

\subsection*{Ternary three-axis exclusion}
Let \(B\) be the \(27\times8\) matrix with columns
\[
 (e_i-e_2)\otimes(e_j-e_2)\otimes(e_k-e_2),\qquad
 i,j,k\in\{0,1\}.
\]
These columns form a basis of the line-sum kernel: the eight
entries of the binary subcube are free, and the remaining entries
are forced by setting the line sums to zero. For a candidate support
\(S\), the supported kernel corresponds under this basis to
\(\ker B_{S^c,:}\). A circuit with support exactly \(S\) exists if
and only if this kernel has dimension one and the image of a nonzero
generator has no zero on \(S\). Each such support gives one circuit
up to sign and primitive normalization.

A support of a nonzero kernel array cannot meet any line in exactly
one point. Let \(\mathcal L\) be the set of 9-bit masks whose
\(3\times3\) arrays have no row or column of cardinality one.
For the three layers \(a,b,c\in\mathcal L\), the vertical-line
condition is
\[
 a\mathbin{|}b\mathbin{|}c=(a\mathbin{\&}b)
       \mathbin{|}(b\mathbin{\&}c)\mathbin{|}(c\mathbin{\&}a),
\]
where \(|\) and \(\&\) are bitwise OR and AND. Nonempty candidates are
tested with the following exhaustive algorithm; the exact computation
uses lexicographic point order with the last coordinate fastest.
\begin{verbatim}
L = all masks 0..511 passing the row and column tests
for (a,b,c) in L x L x L:
    if union empty or vertical-line test fails: continue
    S = cells represented by the three masks
    C = B restricted to rows outside S
    if rank(C mod 10007) != 7: continue
    v = a nonzero rational null vector of C
    g = B v
    if support(g) != S: continue
    count max(abs(g_nonzero)) / min(abs(g_nonzero))
\end{verbatim}
All square minors of \(C\) have order at most 8 and entries
in \(\{-1,0,1\}\). Hadamard's bound gives absolute determinants
at most \(8^4=4096<10007\); since 10007 is prime, modular rank
equals rational rank. The null-vector and ratio tests are exact.
The independent audit recorded the following counts:
\begin{center}
\begin{tabular}{lr}
\toprule
Admissible layer masks & 50\\
Nonempty candidate supports & 21,739\\
Circuits of ratio 1 & 201\\
Circuits of ratio 2 & 594\\
Total circuits (up to sign) & 795\\
\bottomrule
\end{tabular}
\end{center}
The code and results are
\texttt{repro/HIA-audit/phase1/fast\_enum.py} and its JSON/log outputs.
A second enumeration uses the supported line-incidence matrices
directly (\texttt{independent.py enumerate}) and agrees.
The original HIA catalogue is also included: the Lean finite
coverage proof checks that a support meeting no line in one point
either contains a catalogue circuit or contains an odd cycle
of two-point lines (which forces a zero and rules out that support).
The catalogue contains 795 circuits, each with magnitudes at most 2.
Thus there is no missing candidate with ratio 3.

\subsection*{Explicit witnesses}
For each of the following tables the nonzero cells alone are listed,
and all other cells are zero. A digit string represents the tuple
of its digits, in axis order; entries grouped on a row have the
common coefficient in the left column.
\input{hia-witness-tables.tex}
For the 44-cell array (on \([3]^4\)) the exact restricted rank is 43,
and for the 17-cell array (on \([4]^3\)) it is 16.
In both cases all line sums vanish and the greatest common divisor
of the coefficients is one. Rank plus the nonzero kernel vector
proves that each supported kernel is a line. The latter array
uses only symbols 0,1,2, so it may also be regarded as a ternary
three-axis circuit. The same data appear in
\texttt{critical\_circuits\_explicit.json} and in the Lean
tables \texttt{T34}, \texttt{T43}; the audit's
\texttt{phase2/list\_check.py} checks their agreement.
The ratio-4 example mentioned in Theorem 1B is
\texttt{q4\_D3\_kappa4.txt} (31 cells, exact rank 30).
All of these files are under \texttt{repro/HIA-audit}
(with the data in \texttt{source\_snapshot/data}).

\section{Appendix B. A uniform two-magnitude construction}\label{app:hia-family}
This appendix records the explicit HIA construction, including the
finite conditions used in the induction. We use \(a,b\) for its two
positive parameters so that the \(r\) of Section 1 is reserved for
the critical ratio.

\subsection*{States and rigidity}
For \(n=a+b\), distinguish the following six lines in \([n]^3\):
\[
 (\cdot,0,0),\ (\cdot,1,1),\ (0,\cdot,1), (1,\cdot,0),\ (0,0,\cdot),\ (1,1,\cdot).
\]
Call these special lines. A state consists of two nonzero
\(\{-1,0,1\}\)-valued arrays \(U,V\) on \([n]^3\) with disjoint
supports. The line sums are respectively \(a,-b\) on each
special line, and zero on all other lines. There are markers
\(t\in\operatorname{supp}U\), \(u\in\operatorname{supp}V\),
with \(V(u)=+1\). The rigidity requirement is that any rational
array \(h\) on their union, with zero sums on every nonspecial
line and \(h(t)=h(u)=0\), is zero.

The nonspecial supported kernel is then precisely
\(\operatorname{span}_{\mathbb Q}\{U,V\}\): both vectors belong
to it, and evaluation at \(t,u\) is injective by rigidity.
Imposing the special lines gives the single coefficient equation
\(a\lambda-b\mu=0\) for \(\lambda U+\mu V\).
Consequently
\[
 g=\frac{bU+aV}{\gcd(a,b)}
\]
is primitive, has nonzero support equal to the union, and is a circuit
with its set of nonzero magnitudes equal to
\(\{a/\gcd(a,b),b/\gcd(a,b)\}\).
For the first induction step below, require additionally \(U(t)=-1\),
all coordinates of \(t,u\) at least 2, and
\(t_j\ne u_j\) separately for each of the three axes.
For the second step, an extra marker \(v\in\operatorname{supp}V\)
is used, satisfying \(V(v)=+1\) and \(u_j,v_j\ge2\),
\(u_j\ne v_j\) for each axis. No coordinate condition on \(t\)
is needed for that step.

\subsection*{The local arrays}
Introduce two new symbols \(\alpha=n,\ \beta=n+1\) on each axis.
Let \(E(\alpha,\beta)\) be the following signed array (zero elsewhere):
\begin{center}
\begin{tabular}{cl}
\toprule
Value & Cells\\
\midrule
\(+1\) & \((0,0,\alpha),(\alpha,0,0),(1,\alpha,0),(1,1,\beta)\)\\
       & \((\alpha,1,1),(0,\alpha,1),(\alpha,\alpha,\alpha),(\alpha,\alpha,\beta)\)\\
\(-1\) & \((\alpha,0,\alpha),(\alpha,\alpha,0),(1,\alpha,\beta)\)\\
       & \((\alpha,1,\beta),(\alpha,\alpha,1),(0,\alpha,\alpha)\)\\
\bottomrule
\end{tabular}
\end{center}
Direct summation gives boundary sum \(+1\) on each special line and
zero elsewhere. For triples \(x,y\) differing in every coordinate,
let \(Q(x,y)\) be the alternating cube on
\(\prod_{j=1}^3\{x_j,y_j\}\), with value \(+1\) at \(x\).
Its value changes sign on replacing one coordinate of \(x\) by
the corresponding coordinate of \(y\). It has zero line sums.

\subsection*{Step I: \((a,b)\) to \((a+1,b+1)\)}
Assume the first step's marker conditions. Put
\(\bar\alpha=(\alpha,\alpha,\alpha)\), \(\bar\beta=(\beta,\beta,\beta)\)
and define
\begin{align*}
 U'&=U+E(\alpha,\beta)+Q(t,\bar\alpha),\\
 V'&=V-E(\beta,\alpha)-Q(u,\bar\beta),\\
 t'&=(t_1,t_2,\alpha),\qquad u'=(u_1,u_2,\beta).
\end{align*}
Here the triples are indexed by \(1,2,3\).
The old cells \(t,u\) cancel, as do the cells \(\bar\alpha,\bar\beta\)
inside the added arrays. Direct inspection of their lists gives
38 new cells, disjoint between the two arrays, with values \(\pm1\).
There are no remaining overlaps with the old support. The marker
values at \(t',u'\) are \(-1,+1\), respectively, and their
coordinate conditions persist. The boundary sums change to
\(a+1,-(b+1)\).

To verify rigidity, take a supported \(h\) satisfying the nonspecial
line sums and vanishing at \(t',u'\). Use only lines whose two
fixed coordinates include a new symbol. They are nonspecial and
cannot contain any old cell. The finite forcing check below implies
all 38 new cells of \(h\) vanish. The old restriction consequently
has zero nonspecial sums; it also vanishes at the deleted markers
\(t,u\). Old rigidity gives \(h=0\).
An extra marker \(v\) satisfying the second-step conditions, if present,
is not removed and retains those conditions with \(u'\):
the first two coordinates of \(u\) are unchanged and its third
coordinate is new. The new support size equals the old size plus 36.

\subsection*{Step II: \((a,b)\) to \((a,b+2)\)}
With the second step's marker conditions, keep \(U,t\) fixed and put
\begin{align*}
 F&=-E(\alpha,\beta)-Q(v,\bar\alpha),\\
 G&=-E(\beta,\alpha)-Q(u,\bar\beta),\\
 V'&=V+F+G,\\
 u'&=(u_1,u_2,\beta),\qquad v'=(v_1,v_2,\alpha).
\end{align*}
The old markers \(u,v\) cancel, the remaining new supports
are disjoint, the boundary sums become \(a,-(b+2)\), and the
new markers \(u',v'\) have value \(+1\) and differ in each coordinate.
For rigidity suppose \(h(t)=h(u')=0\) and all nonspecial sums
of \(h\) vanish. Let \(\lambda=h(v')\) and \(k=h-\lambda F\).
Since \(F(u')=0,F(v')=1\), \(k\) vanishes at both new markers.
It satisfies the nonspecial line sums. The same local forcing
check (with the two new symbol roles in the indicated order) gives
zero at every new cell. There are no other new cells in \(F\)
beyond the new support. On old cells, \(F\) is nonzero only
at \(v\), where it is \(-1\); thus \(k\) is supported on the old
union, vanishes at \(t,u\), and has nonspecial sums zero.
Old rigidity implies \(k=0\). As \(h(v)=0\) (the cell was deleted),
\(k(v)=\lambda=0\), so \(h=0\). This step is valid with either
sign at the fixed marker \(t\).

\subsection*{Finite induction checks and base states}
For both steps the local calculation is uniform, not a test at a
few alphabet sizes. Separately in each coordinate replace the
distinct marker symbols by 2 and 3, fix the boundary symbols
0 and 1, and replace the fresh symbols by 4 and 5. These are
injective relabelings of precisely the symbols occurring in the
added arrays. The relevant new-line incidence relation is unchanged:
a line has a new fixed coordinate, hence no old point of the state
can lie on it. Form the incidence matrix on the 38 new cells
using these lines, and append two rows setting the new markers
to zero. The exact check yields rank 38 in both steps.
Equivalently, beginning with the two new markers, repeatedly set
a sole remaining cell on one such line to zero. In both cases there
are 36 successful further eliminations.
The explicit forcing traces are \texttt{phase2/force\_11.json}
and \texttt{phase2/force\_02.json}; the short verifier
\texttt{phase2/check.py} checks the lists, ranks and marker values
in addition to the line sums and the old-cell cancellations.
These files are in the independent audit reproduction directory.

For base states, the file in the following table lists a weighted
array on \([a+b]^3\); separate cells of magnitude \(b\) and \(a\),
and divide their signed values by \(b\) and \(a\), respectively, to
obtain \(U,V\). Here \(a<b\), so the separation is unambiguous.
The unnormalized weighted base for \((2,4)\) is deliberately retained;
divide by the common divisor only when taking its primitive circuit.
The data files (under \texttt{source\_snapshot/data}) and their
exact checks are included.
\begin{center}
\small
\begin{tabular}{ccrr}
\toprule
\((a,b)\) & Data file stem & Cells & Nonspecial rank\\
\midrule
\((2,3)\) & \texttt{base\_2\_3} & 56 & 54\\
\((1,4)\) & \texttt{base\_1\_4\_1} & 58 & 56\\
\((1,5)\) & \texttt{base\_1\_5\_2} & 82 & 80\\
\((2,3)\) & \texttt{base\_2\_3\_C} & 58 & 56\\
\((2,4)\) & \texttt{base\_2\_4\_2} & 82 & 80\\
\bottomrule
\end{tabular}
\end{center}
The markers, in the same order, are:
\begin{center}
\small
\begin{tabular}{cclll}
\toprule
\((a,b)\)& \(U(t)\)& \(t\)&\(u\)&\(v\) (if needed)\\
\midrule
\((2,3)\)&\(-1\)&\((3,4,4)\)&\((2,3,2)\)&---\\
\((1,4)\)&\(+1\)&\((0,0,4)\)&\((2,2,4)\)&\((3,4,2)\)\\
\((1,5)\)&\(+1\)&\((0,0,5)\)&\((2,2,2)\)&\((3,5,3)\)\\
\((2,3)\)&\(-1\)&\((3,4,2)\)&\((4,2,4)\)&\((2,4,3)\)\\
\((2,4)\)&\(-1\)&\((3,4,5)\)&\((2,3,4)\)&\((3,2,3)\)\\
\bottomrule
\end{tabular}
\end{center}
Each rank equals the support size minus two; the two arrays
are independent in this nonspecial supported kernel. This verifies
rigidity from their nonzero marker values. The boundary sums,
coefficient sets, support disjointness, and coordinate conditions
are checked in the same file and accompanying log.
The first base and Step I repeated \(r-2\) times give the critical
construction for all \(r\ge2\), with support
\(56+36(r-2)\) and alphabet \(2r+1\).

For Theorem 1B, if \(a=b\) use the alternating binary cube. The pair
\((1,2)\) uses the 17-cell certificate; \((1,3)\) uses
\texttt{base\_1\_3\_1.txt}, a 36-cell circuit on \([4]^3\) with
nonzero magnitudes 1 and 3. If \(a=1,b\ge4\), start from the
\((1,4)\) or \((1,5)\) state of matching parity and apply Step II
until \(b\) is reached. If \(a\ge2,b>a\), use the last two rows of the
base table: choose \((2,3)\) for an odd difference and \((2,4)\)
for an even difference. Apply Step I exactly \(a-2\) times and
then Step II until \(b\) is reached. The initial difference is 1
or 2 and never exceeds the target difference. Thus all steps
are available and the alphabet size is exactly \(a+b\) before
any zero extension. This proves Theorem 1B.

\subsection*{Topological interpretation and scope}
Give the three copies of \([n]\) distinct vertex colors, say
\(X,Y,Z\). A triple denotes the triangle \([x,y,z]\) in the
join of the three discrete vertex sets. Its oriented boundary is
\[
 [y,z]-[x,z]+[x,y].
\]
Negating the row family for edges of type \([x,z]\) makes the
boundary matrix the line-sum matrix. Thus a three-axis circuit
is a support-minimal rational 2-cycle, normalized integrally.
This incidence interpretation is classical in multidimensional
transportation and simplicial matroids [B, MR].
After restoring the boundary signs, the six special lines are the
edges of a hexagon. The array \(E\) has its signed hexagonal
boundary; \(Q\) is the signed octahedral sphere on the selected
two vertices of each color. These are geometric interpretations of
the explicit arrays, not extra topological hypotheses. The pertinent
features of the construction are the prescribed two magnitudes,
the budget of \(a+b\) symbols, the support estimate in the critical
case, and the verified rigidity, rather than the boundary-operator
correspondence itself.

%% file: hia-witness-tables.tex
\begin{center}
\small
\textbf{\(q=3,D=4\): 44 cells}\par
\begin{tabular}{rl}
\toprule
Value & Cell tuples\\
\midrule
\(-2\) & 0001, 0010, 0211, 2011\\
\(-1\) & 0012, 0021, 0100, 0111, 0202, 0220, 1000, 1011\\
 & 1201, 1210, 2002, 2020, 2101, 2110, 2200, 2212\\
 & 2221\\
\(+1\) & 0000, 0002, 0020, 0101, 0110, 0201, 0210, 0212\\
 & 0221, 1001, 1010, 1200, 1211, 2001, 2010, 2012\\
 & 2021, 2100, 2111, 2202, 2211, 2220\\
\(+3\) & 0011\\
\bottomrule
\end{tabular}
\end{center}
\begin{center}
\small
\textbf{\(q=4,D=3\): 17 cells}\par
\begin{tabular}{rl}
\toprule
Value & Cell tuples\\
\midrule
\(-2\) & 122\\
\(-1\) & 012, 021, 101, 110, 202, 211, 220\\
\(+1\) & 011, 022, 102, 112, 120, 121, 201, 210\\
 & 222\\
\bottomrule
\end{tabular}
\end{center}